\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{^{\top}}
\newcommand{\age}{\operatorname{age}}

\title[What the tree of survivors determines]{What the tree of survivors determines\\ about state changes and lost lineages}
\author{Chris Ozols}
\date{December 30, 2026; version 2}

\begin{document}

\begin{abstract}
Suppose we know exactly the probability $p$ that a founder has living descendants, and the law of their dated family tree with the present state of each of them, for example whether its genome carries a certain feature. What does this determine about how the states changed, and what does it leave open about the lineages that died out? We answer this for multitype birth--death processes with finitely many states and time-dependent rates. A lineage splits into two lineages in its own state, dies, or switches to another state, at rates that depend on its state and on the age before the present. Splitting rates are positive and continuously differentiable, the other rates are continuous, and every state can be reached from every other one by switches whose rates are positive at all ages. Lineages are independent, the founder's state and age $T$ are known, and all living lineages are sampled. This survivors' law determines the splitting and switching rates seen on the tree of survivors at every age, and these rates and $p$ determine it. The models with this law correspond exactly to the nonnegative solutions of a differential inequality for the odds of being lost, with given boundary values. At any one age strictly between $0$ and $T$ there is a cutoff for $p$. Up to it, the expected numbers of lost lineages in the different states can be any positive numbers. Above it, their sum has a sharp upper bound, which we give. We also characterize the losses that are possible together at several ages. Models with the same survivors' law can have opposite directions of change. For two states with equal seen splitting rates we find how much cumulative excess death is needed to hide or reverse the direction, with the best possible constant. For one state, the characterization is due to Louca and Pennell, for trees conditioned on survival, and our results on losses follow quickly. The theorems have been proved in Lean~4, in terms of loss odds and likelihood equations. The question and proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

Almost everything we know about how genomes change comes from lineages that still have living members. Lineages whose genomes changed in a harmful way may have vanished without a record. We ask how far even perfect knowledge of the living can take us. Suppose we knew exactly the law of the dated family tree of the living descendants of one ancestor, with the present state of each of them, for example whether its genome carries a certain feature. What does this determine about how the states changed, and what does it leave open about the lineages that died out?

In the model below, the law determines the ancestor's chance of having living descendants and, at every age, the rates at which the lineages with living descendants split and switch. Two models that agree in these data have the same law, so everything else that the law determines follows from them. The law can leave open whether the feature is gained faster than it is lost. How many lost lineages it leaves room for depends on the ancestor's chance. At any one age strictly between the present and the ancestor's age there is a cutoff for this chance. Up to the cutoff, the expected numbers of lost lineages in the different states can be any positive numbers. Above it, there is a sharp upper bound for their total. If the chance is less than~$1$, then the proportions of these numbers can be prescribed at finitely many such ages at once, as long as the numbers may be small.

It is well known that survivors give a distorted picture. Maddison, Midford and Otto~\cite{MMO07}, who introduced the model for two states and constant rates, warn that if we ignore the effect of a state on speciation, ``we would interpret the state's abundance to reflect a higher rate of change toward it, even if in fact the rates of change were equal to and from the state''. Celentano, DeWitt, Prillo and Song~\cite{CDPS25} give the exact formulas for the distortion and its direction, and they show that the tree of survivors is itself the tree of a process without death. For one state, Louca and Pennell~\cite{LP20} described all models with the same law of trees and called them a congruence class. For multi-type processes, Dieselhorst and Stadler~\cite{DS26} wrote in April 2026: ``The congruence classes of such processes have not been characterized yet.'' They call the study of these processes an important next step. They have in mind the models of phylodynamics, for example with geographic locations as types, and with sampling at one time or through time. We treat the case in which all lineages alive today, and no others, are sampled, and their states are known.

\subsection*{The model}
Let $S$ be a finite set of states and $T>0$. The \emph{age} $x\in[0,T]$ is the time before the present. A \emph{model} consists of functions $\lambda_i,\mu_i,q_{ij}$ on $[0,T]$, for $i,j\in S$ with $i\ne j$, such that
\begin{enumerate}
\item[(M1)] $\lambda_i$ is continuously differentiable and positive;
\item[(M2)] $\mu_i$ and $q_{ij}$ are continuous and nonnegative;
\item[(M3)] from every state one can reach every other state by steps $i\to j$ for which $q_{ij}$ is positive on all of $[0,T]$.
\end{enumerate}
A lineage in state $i$ at age $x$ splits at rate $\lambda_i(x)$ into two lineages in state~$i$, dies at rate $\mu_i(x)$, and switches to state $j\ne i$ at rate $q_{ij}(x)$. So states do not change at splits. Different lineages are independent. There is one founder, at age $T$, in a known state $o\in S$. All lineages alive today are sampled, and their states are known. The rates are bounded, so the expected number of lineages stays finite. When we compare models, $S$, $T$ and $o$ are the same.

A lineage is \emph{lost} if it has no living descendants, and \emph{surviving} otherwise. Let $E_i(x)$ be the probability that a lineage in state $i$ at age $x$ is lost, and $s_i=1-E_i$. Then
\begin{equation}\label{eq:E}
E_i'=\mu_i-(\lambda_i+\mu_i)E_i+\lambda_iE_i^2+\sum_{j\ne i}q_{ij}(E_j-E_i),\qquad E_i(0)=0 .
\end{equation}
Indeed, if a lineage starts a short time $h$ earlier, then up to terms of order $h^2$ at most one event happens in this time. After a split both sides have to be lost, and a switch replaces $i$ by $j$.

A \emph{dated tree} $t$ is either a tip with a state, and then $\age(t)=0$, or a split at an age $x>0$ into a left and a right dated tree with ages less than $x$, and then $\age(t)=x$. A fair coin decides which side of a split is called left. We only consider dated trees with $\age(t)<T$. For $x\in[\age(t),T]$ let $D^t_i(x)$ be the density, with respect to the split ages, of the event that the survivors of a lineage in state $i$ at age $x$ form the tree $t$ with its tip states. As above,
\begin{equation}\label{eq:D}
(D^t_i)'=-(\lambda_i+\mu_i)D^t_i+2\lambda_iE_iD^t_i+\sum_{j\ne i}q_{ij}(D^t_j-D^t_i)\qquad\text{on }[\age(t),T],
\end{equation}
because at a hidden split either side can be the lost one. If $t$ is a tip with state $k$, the starting value $D^t_i(0)$ is $1$ for $i=k$ and $0$ otherwise. If $t$ splits at age $x$ into $l$ and $r$, it is $D^t_i(x)=\lambda_i(x)D^l_i(x)D^r_i(x)$. For two states and constant rates, \eqref{eq:E} and~\eqref{eq:D} are the equations of~\cite{MMO07}.

The \emph{survivors' law} of a model consists of the founder's chance $p=s_o(T)$ and the numbers $D^t_o(T)$ for all dated trees $t$ with $\age(t)<T$. These densities are continuous in the split ages. So this is the same as the law of the random tree of survivors with its tip states, where the empty tree has probability $1-p$. The states at the splits and along the branches are not part of it.

\subsection*{What is determined}
The \emph{seen rates} of a model are
\begin{equation}\label{eq:seen}
b_i=\lambda_is_i,\qquad a_{ij}=q_{ij}\,\frac{s_j}{s_i}\quad(i\ne j).
\end{equation}
We will see that $s_i>0$. By~\cite[Theorem~1 and Eq.~3]{CDPS25}, if the founder is surviving, then the tree of survivors with all its states has the law of the process with splitting rates $b_i$, switching rates $a_{ij}$ and no death. For $f\colon S\to\R$ we write $(Af)_i=\sum_{j\ne i}a_{ij}(f_j-f_i)$. The \emph{loss odds} are
\[
w_i=\frac{E_i}{1-E_i}=\frac1{s_i}-1 .
\]
Let $N_i(x)$ be the number of lineages in state $i$ at age $x$. Given all lineages at age $x$, each one in state $i$ is lost with probability $E_i(x)$. So $E_i(x)\,\E N_i(x)$ is the expected number of lineages in state $i$ at age $x$ that leave nothing, and $s_i(x)\,\E N_i(x)$ is the expected number of those that leave something. For $0<x<T$ the loss odds $w_i(x)$ are the first number divided by the second. All families are counted here, also those that vanish completely.

\begin{theorem}\label{thm:main}
Let $M=(\lambda,\mu,q)$ be a model as above, with the seen rates $b,a$ and the founder's chance~$p$.
\begin{enumerate}
\item[(a)] A model $\tilde M$ has the same survivors' law as $M$ if and only if it has the same founder's chance $\tilde p=p$ and the same seen rates $\tilde b=b$ and $\tilde a=a$ on $[0,T]$.
\item[(b)] A function $w\colon[0,T]\to\R^S$ is the loss odds of a model with the same survivors' law as $M$ if and only if every $w_i$ is continuously differentiable, $w(0)=0$, $w_o(T)=\frac1p-1$, $w_i\ge0$, and
\begin{equation}\label{eq:ineq}
w_i'\ \ge\ \sum_{j\ne i}a_{ij}(w_j-w_i)-b_iw_i(1+w_i)\qquad\text{on }[0,T]\text{ for all }i .
\end{equation}
\item[(c)] In this case the model is unique, and its rates of splitting, of death and of switching from $i$ to $j$ are
\begin{equation}\label{eq:inverse}
b_i(1+w_i),\qquad \frac{w_i'-(Aw)_i+b_iw_i(1+w_i)}{1+w_i},\qquad a_{ij}\,\frac{1+w_j}{1+w_i}.
\end{equation}
\end{enumerate}
\end{theorem}

The ``if'' part of (a) is contained in the theorem of~\cite{CDPS25}, and~\eqref{eq:inverse} is what one gets by solving~\eqref{eq:seen} and~\eqref{eq:E} for the rates. The other direction of~(a) says that the tip states are enough, although the states inside the tree are not observed. Its proof uses only trees with two and three tips.

For one state there are no switching rates, and $b=\lambda s$ is the ``pulled speciation rate'' of Louca and Pennell. They show in~\cite{LP20} that two models are congruent if and only if these rates agree, and that every death rate $\mu^*\ge0$ occurs in the given class with a suitable splitting rate. Their laws are conditioned on survival, so the founder's chance does not enter. Here the empty tree is part of the law, and the founder's chance has to agree as well. They also allow that only a fraction of the living lineages is sampled.

\subsection*{What was lost}
\begin{corollary}\label{cor:count}
Let $0<x<T$. Let $m_i$ be the expected number of surviving lineages in state $i$ at age $x$, and let $h_i$ be the probability that there is exactly one surviving lineage at age $x$ and that it is in state $i$.
\begin{enumerate}
\item[(a)] The expected number of lost lineages in state $i$ at age $x$ is $m_iw_i(x)$. The expected number of those that belong to a family with living members is $(m_i-h_i)w_i(x)$.
\item[(b)] The numbers $m_i$ and $h_i$ are determined by the survivors' law, and $m_i>h_i$.
\end{enumerate}
\end{corollary}

So it is enough to know which loss odds are possible. By~\eqref{eq:inverse}, equality holds in~\eqref{eq:ineq} exactly where the death rates are~$0$. For $0\le s<T$ and $v\in[0,\infty)^S$ let $u\mapsto\Phi_{u,s}(v)$ be the solution on $[s,T]$ of
\begin{equation}\label{eq:flow}
z_i'=\sum_{j\ne i}a_{ij}(z_j-z_i)-b_iz_i(1+z_i)\quad(i\in S),\qquad z(s)=v .
\end{equation}
By Lemma~\ref{lem:flow} it exists, is unique and is nonnegative. We say that $v$ is \emph{carried over} from age $s$ to $\Phi_{u,s}(v)$ at age~$u$. These are the loss odds at age $u$ if they are $v$ at age $s$, if nothing dies in between, and if the seen rates are kept fixed. Clearly $\Phi_{u,s}(0)=0$.

\begin{theorem}\label{thm:several}
Let $M$ be a model as above, let $0=x_0<x_1<\dots<x_k<T$ with $k\ge1$, let $v_0=0$ and $v_1,\dots,v_k\in\R^S$. There exists a model with the same survivors' law as $M$ that has the loss odds $v_j$ at age $x_j$ simultaneously for all $j=1,\dots,k$ if and only if
\begin{enumerate}
\item[(i)] for $0\le j<k$, the vector $v_{j+1}$ is equal to $\Phi_{x_{j+1},x_j}(v_j)$ or larger than it in every state;
\item[(ii)] $\Phi_{T,x_k}(v_k)_o\le\frac1p-1$.
\end{enumerate}
\end{theorem}

Here (i) for $j-1$ gives $v_j\ge0$, so that $v_j$ can be carried over. For one age $x$ the theorem says that $v$ is possible if and only if
\begin{equation}\label{eq:oneage}
v=0\ \text{ or }\ v_i>0\text{ for all }i,\qquad\text{and}\qquad\Phi_{T,x}(v)_o\le\tfrac1p-1 .
\end{equation}

\begin{corollary}\label{cor:prop}
Let $M$ be a model with $p<1$, let $0<x_1<\dots<x_k<T$, and for each $j$ let $\pi_{ji}>0$ with $\sum_i\pi_{ji}=1$. For every $\delta>0$ there are $\eps_1,\dots,\eps_k\in(0,\delta)$ and one model with the same survivors' law as $M$ in which the expected number of lost lineages in state $i$ at age $x_j$ is $\eps_j\pi_{ji}$ for all $i$ and $j$. If $k=1$, then every small enough $\eps_1>0$ will do. All this is also true for the lost lineages that belong to a family with living members.
\end{corollary}

\subsection*{How many losses can be hidden at one age}
Let $0<x<T$. For $v\in[0,\infty)^S$ let $g(v)=\Phi_{T,x}(v)_o$. Let $e_i$ be the $i$th unit vector and $\mathbf 1=(1,\dots,1)$.

\begin{theorem}\label{thm:cap}
Let $M$ be a model as above, let $0<x<T$, and let $m_i$ be as in Corollary~\ref{cor:count}.
\begin{enumerate}
\item[(a)] The limit $H=\lim_{L\to\infty}g(L\mathbf 1)$ exists, and $0<H<\infty$. For every single state $j$ we also have $\lim_{L\to\infty}g(Le_j)=H$.
\item[(b)] The following holds if and only if $p\le1/(1+H)$: for all numbers $n_i>0$ there is a model with the same survivors' law as $M$ in which the expected number of lost lineages in state $i$ at age $x$ is $n_i$ for all $i$.
\item[(c)] Let $1/(1+H)<p<1$. For every $i$ there is exactly one $R_i>0$ with $g(R_ie_i)=\frac1p-1$. The least upper bound of the expected total number of lost lineages at age $x$, over all models with the same survivors' law as $M$, is $\max_im_iR_i$. It is attained if and only if there is only one state.
\end{enumerate}
\end{theorem}

If $p=1$, then nothing is lost at any age, since $g(v)>0$ for $v\ne0$ by Lemma~\ref{lem:flow}(b). The number $H$ depends on $x$, $T$, $o$ and the seen rates on $[x,T]$. It cannot happen that some states can hide arbitrarily many losses and others cannot. Of the numbers $m_i$, the proof of~(c) uses only that they are positive. So for any weights $\omega_i>0$ the least upper bound of $\sum_i\omega_iw_i(x)$ is $\max_i\omega_iR_i$, with the same condition for attainment.

\begin{corollary}\label{cor:special}
Let $M$ be a model with $p<1$, and let $0<x<T$.
\begin{enumerate}
\item[(a)] Suppose that on $[x,T]$ all seen splitting rates are equal to one function~$b$, and let $B=\int_x^Tb\,du$. Then $H=1/(e^B-1)$. So the expected numbers of lost lineages at age $x$ can be any positive numbers if and only if $p\le1-e^{-B}$.
\item[(b)] Let there be only one state, let $B$ be as in~{\rm(a)}, and let $p>1-e^{-B}$. Then the largest possible expected number of lost lineages at age $x$ is
\[
\frac{p(1-p)e^{2B}}{1-(1-p)e^B} ,
\]
and it is attained.
\end{enumerate}
\end{corollary}

For one state, Theorems~\ref{thm:several} and~\ref{thm:cap} are essentially known or follow in a few lines from~\cite{LP20}. In this case~\eqref{eq:E} is $E'=\mu(1-E)-bE$, so $E(x)\exp(\int_0^xb\,du)$ never decreases with $x$, and it is constant where $\mu=0$. In~\cite{Ano26} this function is used to describe all models with a given $b$. At age $T$ its value is $(1-p)\exp(\int_0^Tb\,du)$. This gives $E(x)\le(1-p)e^B$, and this is the bound in Corollary~\ref{cor:special}(b).

For two or more states the numbers $R_i$ can be very different. Let $S=\{1,2\}$, $o=1$, $T-x=1$ and $p=0.8$, with the constant seen rates $a_{12}=1$, $a_{21}=2$, $b_1=1$ and $b_2=2$. A numerical solution of~\eqref{eq:flow} gives $H\approx0.4681$, $R_1\approx2.459$ and $R_2\approx47.99$. At the midpoint of $R_1e_1$ and $R_2e_2$ it gives $g\approx0.2918$, which is more than $\frac1p-1=0.25$. So the midpoint is not possible, although there are possible loss odds arbitrarily close to $R_1e_1$ and to $R_2e_2$. Hence the set of possible loss odds is not convex. These are numerical values and not proved bounds.

The bound in Theorem~\ref{thm:cap}(c) needs the founder's chance. Suppose that we only know the law of the tree of survivors given that the founder is surviving, that is, the numbers $D^t_o(T)/p$.

\begin{proposition}\label{prop:given}
Let $M$ be a model, let $0<x<T$, and let $n_i>0$ for $i\in S$. There is a model $\tilde M$, possibly with another founder's chance $\tilde p$, such that $\tilde D^t_o(T)/\tilde p=D^t_o(T)/p$ for all dated trees $t$ with $\age(t)<T$, and such that, given that the founder is surviving, the expected number of lost lineages in state $i$ at age $x$ is $n_i$ for all $i$.
\end{proposition}

For one state this follows quickly from the result in~\cite{LP20} that every death rate occurs.

\subsection*{What is protected}
\begin{proposition}\label{prop:protected}
Let $M$ and $\tilde M$ be models with the same survivors' law.
\begin{enumerate}
\item[(a)] Let $i_0,i_1,\dots,i_n=i_0$ be a closed route of states with $i_{k-1}\ne i_k$. At every age, the product $\prod_{k=1}^nq_{i_{k-1}i_k}$ is the same for both models, and it is equal to $\prod_{k=1}^na_{i_{k-1}i_k}$.
\item[(b)] If in each of the two models the splitting rate does not depend on the state, then $q=\tilde q$ on~$[0,T]$.
\end{enumerate}
\end{proposition}

For two states, (a) says that the product of the gain rate and the loss rate at any one age is determined. Both parts follow quickly from Theorem~\ref{thm:main}(a) and~\eqref{eq:seen}, and in~(a) the factors $s_j/s_i$ cancel. Bauer and Cornu~\cite[Section~2.4]{BC14} use the same cancellation for time-homogeneous Markov processes that are conditioned to use only some of their transitions. They conclude that the ratio of the products in the two directions of a cycle does not change.

\subsection*{How far the direction can be reversed}
Let $S=\{0,1\}$, where $1$ means that the feature is present. So $q_{01}$ is the gain rate and $q_{10}$ is the loss rate. By~\eqref{eq:seen},
\begin{equation}\label{eq:ratio}
\frac{q_{01}}{q_{10}}=\frac{a_{01}}{a_{10}}\Bigl(\frac{s_0}{s_1}\Bigr)^2 .
\end{equation}

\begin{proposition}\label{prop:pair}
Let $T=3$, $o=0$, and let $b_0=b_1=1$, $a_{01}=2$ and $a_{10}=1$ be constant. For $d=1$ and for $d=6$ the loss odds $w_0=3x$, $w_1=dx$ and the formulas~\eqref{eq:inverse} define a model with these seen rates and $p=\frac1{10}$. Its rates are
\begin{gather*}
\lambda_0=1+3x,\qquad\lambda_1=1+dx,\qquad q_{01}=\frac{2(1+dx)}{1+3x},\qquad q_{10}=\frac{1+3x}{1+dx},\\
\mu_0=\frac{3+(9-2d)x+9x^2}{1+3x},\qquad\mu_1=\frac{d+(2d-3)x+d^2x^2}{1+dx}.
\end{gather*}
The two models have the same survivors' law. At every age $x\in[\frac12,3]$ we have $q_{01}<q_{10}$ for $d=1$ and $q_{01}>q_{10}$ for $d=6$.
\end{proposition}

At age $1$ the rates are as follows. The first column belongs to the tree of survivors.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lccc}
at age $1$ & seen & $d=1$ & $d=6$\\ \hline
gain rate $q_{01}$ & $2$ & $1$ & $7/2$\\
loss rate $q_{10}$ & $1$ & $2$ & $4/7$\\
splitting rates $(\lambda_0,\lambda_1)$ & $(1,1)$ & $(4,2)$ & $(4,7)$\\
death rates $(\mu_0,\mu_1)$ & $(0,0)$ & $(19/4,1/2)$ & $(9/4,51/7)$
\end{tabular}
\end{center}
Survivors gain the feature twice as fast as they lose it. If all lineages are counted, losses are twice as fast as gains in the first model, and gains are about six times as fast as losses in the second. The product of the two rates is always $2$.

The last result says how much extra death is needed to hide or reverse the direction if the seen splitting rates are equal. We write $u^+=\max(u,0)$.

\begin{theorem}\label{thm:threshold}
{\rm(a)} Let $M$ be a model with $S=\{0,1\}$ and let $0<x\le T$. Suppose that $b_0=b_1$ on $[0,x]$ and that $a_{01}>a_{10}$ but $q_{01}\le q_{10}$ at age $x$. Then
\[
\int_0^x(\mu_0-\mu_1)^+\,du\ >\ \frac12\log\frac{a_{01}(x)}{a_{10}(x)} .
\]

{\rm(b)} The constant $\frac12$ is the best possible. For all $\beta>0$, $g>l>0$, $0<x<T$ and $\eps>0$ there is a model with $S=\{0,1\}$ and the constant seen rates $b_0=b_1=\beta$, $a_{01}=g$, $a_{10}=l$ on $[0,T]$ such that $q_{01}\le q_{10}$ at age $x$ and $\int_0^x(\mu_0-\mu_1)^+\,du<\frac12\log\frac gl+\eps$.
\end{theorem}

Extra death alone is not enough, however. By~\eqref{eq:seen} we have $\lambda_i=b_i/s_i$. So if the seen splitting rates are equal, then the state that survives worse must also split faster. In~(a) this means that $\lambda_0/\lambda_1=s_1/s_0\ge(a_{01}/a_{10})^{1/2}$ at age $x$, by~\eqref{eq:ratio}.

\subsection*{Limits of the result}
The theorems are about the exact law and not about estimates from data. One tree, even a large one, does not give this law, and the proof of Theorem~\ref{thm:main}(a) inverts a matrix that can be close to singular. The ambiguity needs splitting rates that vary with the age. Indeed, $w(0)=0$, so the present rates $\lambda_i(0)=b_i(0)$ are determined. If $\lambda$ is known to be constant, then this determines $\lambda$, the loss odds $w_i=\lambda_i/b_i-1$ and, by~\eqref{eq:inverse}, all other rates. The bound in Theorem~\ref{thm:cap}(c) is for one age at a time. We say nothing about the largest total over several ages. The bounds are for expected numbers and not for the number of lost lineages in one family. The models in the proofs can have very large death rates. If the death rates have a known upper bound, then the bound in Theorem~\ref{thm:cap}(c) still holds, but it need not be sharp. We do not treat states that change at splits, unobserved states, incomplete sampling, fossils, an unknown founder, or lineages that influence each other. The models in Proposition~\ref{prop:pair} are examples and not estimates for real genomes.

\subsection*{Related work}
Dragomir, Allman and Rhodes~\cite{DAR23} consider a multitype model with constant rates and without extinction. They prove that its splitting and switching rates are generically identifiable up to a permutation of the types, from a limit law for one growing tree on which no types are observed. Tarasov and Uyeda~\cite{TU26} study congruence in state-dependent models whose rates do not depend on time. They show that hidden states make every such model congruent with infinitely many others, and they state that no other kind of congruence exists for these models. In our setting there are no hidden states, and the ambiguity comes from rates that depend on the age.

For one state, an anonymous preprint of August 2026~\cite{Ano26}, which calls itself unrefereed, describes all models with a given seen splitting rate by a cumulative loss function. If all living lineages are sampled, this is the function $E(x)\exp(\int_0^xb\,du)$, and Theorem~1 there says that it can be any continuously differentiable function that is $0$ at $x=0$, never decreases and stays below $\exp(\int_0^xb\,du)$. If the quotient $\mu/\lambda$ has a given upper bound~$c$, then Theorem~8 and Corollary~9 there decide, for loss functions that are Lipschitz in a rescaled time, whether given lower and upper bounds at finitely many ages can be met. The criterion consists of finitely many inequalities between the bounds, and for $c>1$ there is one more inequality at each age, which keeps the chance of survival positive. The successor~\cite{Ano26b} adds confidence sets for data. We found no statement about numbers of lost lineages in either of them.

Goel~\cite{Goe26} studies branching diffusions with splitting, death and capture rates that depend on a continuous state and on time. Theorem~1 there gives transformations of the rates that do not change the law of the reconstructed trees. Theorem~3 there classifies the models with the same first moments and the same densities of pairs and of triples, in the limit in which the two splits of a triple come together, if these are known for all sampling times. We use the same limit in Section~\ref{sec:main}, but with finitely many states and only one sampling time. For one state, Goel~\cite[Lemma~2.2]{Goe26b} gives the law of the number of lost lineages at one age that belong to the family of a surviving founder, given the numbers of visible lineages. The use of three tips and of an identity like~\eqref{eq:G} goes back to Chang's work~\cite{Cha96} on Markov models on a fixed tree.

\section{Preliminaries}

Derivatives at the ends of an interval are one-sided.

\begin{lemma}\label{lem:pos}
Let $0\le y<T$, let $B$ be a continuous matrix function on $[y,T]$ with $B_{ij}\ge0$ for $i\ne j$, and let $f'=Bf$ with $f(y)\ge0$. Then $f\ge0$ on $[y,T]$. If $f_k(y)>0$ and $i_0,\dots,i_n=k$ are states with $B_{i_{m-1}i_m}>0$ on $[y,T]$ for $1\le m\le n$, then $f_{i_0}>0$ on $(y,T]$.
\end{lemma}

\begin{proof}
Let $K\ge|B_{ii}|$ for all $i$ on $[y,T]$. Then $g=e^{K(x-y)}f$ solves $g'=(B+KI)g$, where $I$ is the identity matrix and $B+KI$ has nonnegative entries. So all Picard iterates that start with the constant $g(y)\ge0$ are nonnegative, and $g\ge0$. Hence $g'\ge0$, and $g_k>0$ on $[y,T]$. If $g_{i_m}>0$ on $(y,T]$, then $g_{i_{m-1}}'\ge B_{i_{m-1}i_m}g_{i_m}>0$ there, so $g_{i_{m-1}}>0$ on $(y,T]$.
\end{proof}

\begin{lemma}\label{lem:E}
Equation~\eqref{eq:E} has exactly one solution on $[0,T]$, and $0\le E_i<1$. In terms of $s_i=1-E_i$ it reads
\begin{equation}\label{eq:s}
s_i'=\lambda_is_i(1-s_i)-\mu_is_i+\sum_{j\ne i}q_{ij}(s_j-s_i),\qquad s_i(0)=1 .
\end{equation}
\end{lemma}

\begin{proof}
The second form follows by substitution. The right side of~\eqref{eq:E} is locally Lipschitz in $E$, so there is at most one solution. For existence, replace every $E_j$ on the right side by its projection to $[0,1]$. The new right side is globally Lipschitz, so there is a solution on $[0,T]$. Where $E_i\le0$, its derivative is $\mu_i$ plus a sum of nonnegative terms. Where $E_i\ge1$, its derivative is $\mu_i-(\lambda_i+\mu_i)+\lambda_i=0$ plus a sum of nonpositive terms. Since $E_i(0)=0$, it follows that $0\le E_i\le1$. So the projection has no effect, and $E$ solves~\eqref{eq:E}. Finally, \eqref{eq:s} gives $s_i'\ge-(\mu_i+\sum_{j\ne i}q_{ij})s_i$, and hence $s_i>0$.
\end{proof}

Equation~\eqref{eq:D} is linear, so $D^t$ is determined by induction over the tree. Since $s_i>0$, we can pass to $F^t_i=D^t_i/s_i$, which is the density of $t$ given that the lineage is surviving.

\begin{lemma}\label{lem:F}
For every dated tree $t$ with $\age(t)<T$,
\begin{equation}\label{eq:F}
(F^t_i)'=-b_iF^t_i+\sum_{j\ne i}a_{ij}(F^t_j-F^t_i)\qquad\text{on }[\age(t),T].
\end{equation}
If $t$ is a tip with state $k$, then $F^t_i(0)=1$ for $i=k$ and $0$ otherwise. If $t$ splits at age $x$ into $l$ and $r$, then $F^t_i(x)=b_i(x)F^l_i(x)F^r_i(x)$.
\end{lemma}

\begin{proof}
We omit the index $t$. By~\eqref{eq:D} and~\eqref{eq:s}, $s_iF_i'=D_i'-s_i'F_i$ is equal to
\begin{align*}
&s_iF_i\bigl(-\lambda_i-\mu_i+2\lambda_i(1-s_i)-\lambda_i(1-s_i)+\mu_i\bigr)+\sum_{j\ne i}q_{ij}\bigl(s_jF_j-s_iF_i-(s_j-s_i)F_i\bigr)\\
&\qquad=-\lambda_is_i\cdot s_iF_i+\sum_{j\ne i}q_{ij}s_j(F_j-F_i).
\end{align*}
We divide by $s_i$. The starting values follow from $s_i(0)=1$ and $\lambda_iD^l_iD^r_i/s_i=\lambda_is_iF^l_iF^r_i$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

\subsection*{Same seen rates, same law}
Let $\tilde M$ have the same founder's chance and seen rates as $M$. We mark its quantities by a tilde. By induction over the tree, Lemma~\ref{lem:F} gives $\tilde F^t=F^t$ for all $t$. So $\tilde D^t_o(T)=\tilde pF^t_o(T)=D^t_o(T)$.

\subsection*{Same law, same seen rates}
Let $M$ and $\tilde M$ have the same survivors' law. Then $\tilde p=p$, and dividing by $p$ we get $\tilde F^t_o(T)=F^t_o(T)$ for all dated trees $t$ with $\age(t)<T$.

\emph{Step 1: Two and three tips.} Let $0\le x<T$. The value $F_o(T)$ of a solution $F$ of~\eqref{eq:F} on $[x,T]$ depends linearly on $F(x)$. So there are numbers $d_i(x)$ with
\begin{equation}\label{eq:d}
F_o(T)=\sum_id_i(x)F_i(x)\qquad\text{for all solutions $F$ of~\eqref{eq:F} on }[x,T].
\end{equation}
Here $d_i(x)$ is the value of $F_o(T)$ for the solution that starts at $x$ with the $i$th unit vector. By~(M3) there is a route from $o$ to $i$ along which the switching rates $q$, and hence the seen rates $a$, are positive on $[0,T]$. So $d_i(x)>0$ by Lemma~\ref{lem:pos}.

Let $U_{ij}(x)=F^t_i(x)$, where $t$ is the tip with state $j$. As a matrix, $U'=(A-\diag b)U$ and $U(0)=I$, where $A$ has the entries $a_{ij}$ for $i\neq j$ and row sums $0$. So $\det U$ solves a scalar linear equation and is never $0$.

Now let $0<x<T$. For the tree that splits at age $x$ into tips with states $j$ and $k$, \eqref{eq:d} gives
\begin{equation}\label{eq:P}
F^t_o(T)=\sum_id_ib_iU_{ij}U_{ik}\quad\text{at age }x .
\end{equation}
Next let $0<y<x$, and consider the tree that splits at age $x$, whose right side is a tip with state $l$ and whose left side splits at age $y$ into tips with states $j$ and $k$. For its left side, $F_i(y)=b_i(y)U_{ij}(y)U_{ik}(y)$. These values are bounded, and so are the coefficients of~\eqref{eq:F}. So $F_i(x)-F_i(y)=O(x-y)$, and as $y\to x$ we get
\begin{equation}\label{eq:R}
F^t_o(T)\to\sum_id_ib_i^2U_{ij}U_{ik}U_{il}\quad\text{at age }x .
\end{equation}
So the right sides of~\eqref{eq:P} and~\eqref{eq:R} are the same for both models. Let
\[
\Delta=\diag(d_ib_i),\qquad V=\diag(b)U,\qquad V_l=\diag(V_{il})_{i\in S}\ \text{ for }l\in S .
\]
Then $U\T\Delta U=\tilde U\T\tilde\Delta\tilde U$ and $U\T\Delta V_lU=\tilde U\T\tilde\Delta\tilde V_l\tilde U$ for all $l$, on $(0,T)$.

\emph{Step 2: $V=\tilde V$.} Let $G=\tilde UU^{-1}$. The two identities say that $\Delta=G\T\tilde\Delta G$ and $\Delta V_l=G\T\tilde\Delta\tilde V_lG$. By the first one, $G\T\tilde\Delta=\Delta G^{-1}$. We insert this into the second one, cancel $\Delta$ and get
\begin{equation}\label{eq:G}
GV_l=\tilde V_lG,\qquad\text{that is,}\qquad G_{ij}\,(V_{jl}-\tilde V_{il})=0\quad\text{for all }i,j,l .
\end{equation}
So if $G_{ij}\ne0$, then row $j$ of $V$ is equal to row $i$ of $\tilde V$. The matrix $V$ is invertible, so its rows are distinct. Hence every row of $G$ has at most one nonzero entry, and exactly one since $G$ is invertible.

This holds on $(0,T)$, and $G$ is continuous on $[0,T)$ with $G(0)=I$. Let $Z$ be the set of all $x\in[0,T)$ with $G_{ii}(x)\ne0$ for all $i$. It contains $0$ and is open in $[0,T)$. Its complement is open as well. Indeed, if $G_{ii}(x)=0$, then $x>0$ and $G_{ij}(x)\ne0$ for some $j\ne i$. Near $x$ we still have $G_{ij}\ne0$, and so $G_{ii}=0$. Since $[0,T)$ is connected, $Z=[0,T)$. By~\eqref{eq:G}, $V=\tilde V$ on $(0,T)$, and by continuity on $[0,T]$.

\emph{Step 3: $b=\tilde b$ and $a=\tilde a$.} By~\eqref{eq:s} the functions $b_i=\lambda_is_i$ are continuously differentiable. From $V=\diag(b)U$ we get $V'=CV$ with
\begin{equation}\label{eq:C}
C_{ij}=\frac{b_ia_{ij}}{b_j}\quad(i\ne j),\qquad C_{ii}=\frac{b_i'}{b_i}-\sum_{j\ne i}a_{ij}-b_i .
\end{equation}
Since $C=V'V^{-1}$, the matrix $C$ is the same for both models. The terms with $a_{ij}$ cancel in $(Cb)_i$, so $(Cb)_i=b_i'-b_i^2$, that is,
\[
b_i'=\sum_jC_{ij}b_j+b_i^2 .
\]
Both $b$ and $\tilde b$ solve this equation, and $\diag(b(0))=V(0)=\diag(\tilde b(0))$. The right side is locally Lipschitz in $b$, so $b=\tilde b$ on $[0,T]$. By~\eqref{eq:C}, $a_{ij}=C_{ij}b_j/b_i=\tilde a_{ij}$. This proves~(a).

\subsection*{The models with given seen rates}
Parts (b) and (c) follow from~(a) and the next lemma.

\begin{lemma}\label{lem:inverse}
Let $b_i>0$ be continuously differentiable and $a_{ij}\ge0$ continuous on $[0,T]$, and suppose that~{\rm(M3)} holds with $a$ in place of $q$.
\begin{enumerate}
\item[(i)] If a model has the seen rates $b,a$ and the loss odds $w$, then $w$ is continuously differentiable, $w\ge0$, $w(0)=0$,
\begin{equation}\label{eq:w}
w_i'=(Aw)_i-b_iw_i(1+w_i)+\mu_i(1+w_i),
\end{equation}
and the rates of the model are given by~\eqref{eq:inverse}.
\item[(ii)] If $w$ is continuously differentiable, $w\ge0$, $w(0)=0$ and~\eqref{eq:ineq} holds, then~\eqref{eq:inverse} defines a model with the seen rates $b,a$ and the loss odds $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\eqref{eq:E}, $E$ is continuously differentiable, and $0\le E_i<1$. So $w$ is continuously differentiable and nonnegative, and $w(0)=0$. Let $r_i=1+w_i=1/s_i$. Then~\eqref{eq:seen} says that $\lambda_i=b_ir_i$ and $q_{ij}=a_{ij}r_j/r_i$. By~\eqref{eq:s},
\[
r_i'=-r_i\,\frac{s_i'}{s_i}=-r_i\lambda_i(1-s_i)+\mu_ir_i+\sum_{j\ne i}q_{ij}\Bigl(1-\frac{s_j}{s_i}\Bigr)r_i .
\]
Here $r_i\lambda_i(1-s_i)=b_ir_i(r_i-1)$ and $q_{ij}(1-s_j/s_i)r_i=q_{ij}r_i-a_{ij}r_i=a_{ij}(r_j-r_i)$. This is~\eqref{eq:w}, and solving it for $\mu_i$ gives~\eqref{eq:inverse}.

(ii) The functions in~\eqref{eq:inverse} satisfy (M1) and~(M2), where $\mu_i\ge0$ is the inequality~\eqref{eq:ineq}. They also satisfy~(M3), since $q_{ij}>0$ where $a_{ij}>0$. Let $s_i=1/(1+w_i)$. The computation in~(i), read backward, shows that $s$ solves~\eqref{eq:s}. By Lemma~\ref{lem:E}, $1-s_i$ is the probability of being lost in this model. So its loss odds are $w$, and by~\eqref{eq:seen} its seen rates are $b$ and $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}{\rm(b)} and {\rm(c)}]
The seen rates of $M$ satisfy the assumptions of Lemma~\ref{lem:inverse}. Suppose that a model has the same survivors' law as $M$ and the loss odds $w$. By~(a) its seen rates are $b$ and $a$, and $w_o(T)=\frac1p-1$. By Lemma~\ref{lem:inverse}(i) its rates are given by~\eqref{eq:inverse}, and $\mu\ge0$ gives~\eqref{eq:ineq}. Conversely, let $w$ satisfy the conditions in~(b). The model in Lemma~\ref{lem:inverse}(ii) has the seen rates $b,a$ and the founder's chance $1/(1+w_o(T))=p$. By~(a) it has the same survivors' law as~$M$.
\end{proof}

\section{Lost lineages}

\begin{proof}[Proof of Corollary~\ref{cor:count}]
(a) Let $\nu_i=\E N_i(x)$. Then $m_i=\nu_is_i$, and the expected number of lost lineages in state $i$ is $\nu_iE_i=m_iw_i$. Now fix all lineages at age $x$. They are independent from then on. For a lineage $\alpha$ let $\Pi_\alpha$ be the conditional probability that all the others are lost. If $\alpha$ is in state $i$, then with probability $E_i(1-\Pi_\alpha)$ it is lost and the family has living members, and with probability $s_i\Pi_\alpha$ it is the only surviving lineage. Let $\sigma_i$ be the expectation of the sum of $\Pi_\alpha$ over all $\alpha$ in state $i$. Then $h_i=s_i\sigma_i$, and the expected number of lost lineages in state $i$ in families with living members is $E_i\nu_i-E_i\sigma_i=m_iw_i-h_iw_i$.

(b) As functions of the age, the expected numbers satisfy $-\nu_i'=(\lambda_i-\mu_i)\nu_i+\sum_{j\ne i}(q_{ji}\nu_j-q_{ij}\nu_i)$. With~\eqref{eq:s} it follows that
\begin{align*}
-m_i'&=\nu_is_i\bigl(\lambda_i-\lambda_i(1-s_i)\bigr)+\sum_{j\ne i}\bigl(q_{ji}\nu_js_i-q_{ij}\nu_is_i-q_{ij}\nu_i(s_j-s_i)\bigr)\\
&=b_im_i+\sum_{j\ne i}(a_{ji}m_j-a_{ij}m_i),
\end{align*}
with $m_o(T)=p$ and $m_i(T)=0$ for $i\ne o$. So the $m_i$ are determined by $b$, $a$ and $p$. The survivors of the founder form a tip with state $k$ if and only if there is exactly one surviving lineage at age $x$ and its survivors form this tip. Hence $D^t_o(T)=\sum_ih_iU_{ik}(x)$ for the tip $t$ with state~$k$, where $U$ is the matrix from Section~\ref{sec:main}. It is invertible and determined by $b$ and $a$, so the $h_i$ are determined by the survivors' law. Finally, $m_i-h_i$ is the expected number of surviving lineages in state $i$ on the event that there are at least two surviving lineages at age $x$. This is positive. Indeed, since $\lambda>0$, $s>0$ and~(M3) holds, with positive probability there are at least two lineages at age $x$, one of them in state $i$, and all of them are surviving.
\end{proof}

\subsection*{The flow}
We write $c=\frac1p-1$ and
\[
\Psi_i(u,z)=(A(u)z)_i-b_i(u)z_i(1+z_i),
\]
so that~\eqref{eq:flow} is $z'=\Psi(u,z)$, and~\eqref{eq:ineq} says that $w'-\Psi(u,w)\ge0$. Inequalities between vectors hold in every coordinate. Since $s_i>0$, the seen rates $a$ satisfy~(M3) in place of~$q$.

\begin{lemma}\label{lem:comp}
Let $0\le s<t\le T$, and let $z,y\colon[s,t]\to\R^S$ be continuously differentiable with $z(s)\ge y(s)$ and
\begin{equation}\label{eq:comp}
z'-\Psi(u,z)\ \ge\ y'-\Psi(u,y)\qquad\text{on }[s,t].
\end{equation}
Then $z\ge y$ on $[s,t]$. If also $z(s)\ne y(s)$, or if the two sides of~\eqref{eq:comp} are different at some age in $[s,t]$, then $z_i(t)>y_i(t)$ for all $i$.
\end{lemma}

\begin{proof}
Let $f\ge0$ be the difference of the two sides of~\eqref{eq:comp}. Then $d=z-y$ satisfies $d'=Bd+f$ with $B_{ij}=a_{ij}$ for $i\ne j$ and $B_{ii}=-\sum_{j\ne i}a_{ij}-b_i(1+z_i+y_i)$. For $r\in[s,t]$ let $P(\cdot,r)$ be the matrix solution of $P'=BP$ on $[r,t]$ with $P(r,r)=I$. By~(M3) and Lemma~\ref{lem:pos}, with $t$ in place of $T$, the entries of $P(u,r)$ are nonnegative, and they are positive for $u>r$. We have
\[
d(u)=P(u,s)d(s)+\int_s^uP(u,r)f(r)\,dr .
\]
So $d\ge0$. If $d(s)\ne0$, then the first term is positive in every coordinate at $u=t$. If $f_k$ is positive somewhere in $[s,t]$, then it is positive on an interval of positive length, and the integral is positive in every coordinate at $u=t$.
\end{proof}

Let $\underline b>0$ be the minimum of all $b_i$ on $[0,T]$, and let $K>0$ be an upper bound of $b_i+\sum_{j\ne i}a_{ij}$ on $[0,T]$ for all $i$.

\begin{lemma}\label{lem:flow}
Let $0\le s<T$ and $v\in[0,\infty)^S$.
\begin{enumerate}
\item[(a)] Equation~\eqref{eq:flow} has exactly one solution $\Phi_{\cdot,s}(v)$ on $[s,T]$. It is nonnegative, and all its coordinates are at most $\max_iv_i$. At every age $u>s$ they are at most $1/(e^{\underline b(u-s)}-1)$, for all $v$.
\item[(b)] If $v\le v'$, then $\Phi_{u,s}(v)\le\Phi_{u,s}(v')$. If also $v\ne v'$ and $u>s$, then the inequality is strict in every coordinate. For $\delta\ge0$ we have $\Phi_{u,s}(v+\delta\mathbf 1)\le\Phi_{u,s}(v)+\delta\mathbf 1$. So $\Phi_{u,s}$ is continuous.
\item[(c)] Let $z=\Phi_{\cdot,s}(v)$ and $z_i(r)\ge\alpha>0$ for some $r\in[s,T]$. Then $z_i>0$ on $[r,T]$ and
\[
\log\Bigl(1+\frac1{z_i(u)}\Bigr)\le\log\Bigl(1+\frac1\alpha\Bigr)+K(u-r)\qquad\text{for }u\in[r,T].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The right side of~\eqref{eq:flow} is locally Lipschitz in $z$. So there is a unique solution $z$ on a maximal interval. We compare it with constants. The function $0$ solves the equation, so $z\ge0$. Let $R=\max_iv_i$. For $y=R\mathbf 1$ we have $y_i'-\Psi_i(u,y)=b_iR(1+R)\ge0$, so $z\le R\mathbf 1$. Hence $z$ exists on $[s,T]$. For $R>0$ the function
\[
y(u)=\frac1{(1+\frac1R)e^{\underline b(u-s)}-1}
\]
satisfies $y(s)=R$ and $y'=-\underline by(1+y)$. So $y\mathbf 1$ has $(y\mathbf 1)_i'-\Psi_i(u,y\mathbf 1)=(b_i-\underline b)y(1+y)\ge0$, and $z\le y\mathbf 1$.

(b) The first two statements are Lemma~\ref{lem:comp}. If $z=\Phi_{\cdot,s}(v)$ and $y=z+\delta\mathbf 1$, then $y_i'-\Psi_i(u,y)=b_i\bigl(y_i(1+y_i)-z_i(1+z_i)\bigr)\ge0$, and the third one follows. If no coordinates of $v$ and $v'$ differ by more than $\delta$, then $v\le v'+\delta\mathbf 1$ and $v'\le v+\delta\mathbf 1$, so the coordinates of $\Phi_{u,s}(v)$ and $\Phi_{u,s}(v')$ do not differ by more than $\delta$ either.

(c) Since $z\ge0$, we have $z_i'\ge-Kz_i(1+z_i)$. So $z_i$ stays positive, and the derivative of $\log(1+1/z_i)$ is $-z_i'/(z_i(1+z_i))\le K$.
\end{proof}

\subsection*{Several ages}
\begin{lemma}\label{lem:bridge}
Let $0\le s<t\le T$ and $v\in[0,\infty)^S$, and let $q_i>\Phi_{t,s}(v)_i$ for all $i$. There is a continuously differentiable $w\colon[s,t]\to[0,\infty)^S$ with $w(s)=v$ and $w(t)=q$, such that $w'-\Psi(u,w)$ is nonnegative on $[s,t]$ and is $0$ at $s$ and at $t$.
\end{lemma}

\begin{proof}
Let $L(u)=\Phi_{u,s}(v)$, and let $U$ be the solution of $U'=\Psi(u,U)$ with $U(t)=q$. We first fix $\delta_0\in(0,t-s)$ such that $U$ exists and $D=U-L$ is positive in every coordinate on $[t-\delta_0,t]$. Let $C$ be the maximum of all $b_iD_i$ on this interval. Then we choose $\delta\in(0,\delta_0]$ with $\delta C\le\pi$. Let $w=L$ on $[s,t-\delta]$ and
\[
w=L+\theta D,\qquad\theta(u)=\sin^2\varphi(u),\qquad\varphi(u)=\frac{\pi(u-t+\delta)}{2\delta}\qquad\text{on }[t-\delta,t].
\]
Then $w\ge0$, $w(s)=v$ and $w(t)=q$. At $t-\delta$ we have $\theta=\theta'=0$, so $w$ is continuously differentiable. On $[t-\delta,t]$ we have $w=(1-\theta)L+\theta U$, and since $A$ is linear,
\[
w_i'-\Psi_i(u,w)=\theta'D_i-b_i\bigl((1-\theta)L_i^2+\theta U_i^2-w_i^2\bigr)=D_i\bigl(\theta'-b_iD_i\theta(1-\theta)\bigr).
\]
Here $\theta'=\frac\pi\delta\sin\varphi\cos\varphi$ and $\theta(1-\theta)=(\sin\varphi\cos\varphi)^2\le\sin\varphi\cos\varphi$, because $0\le\varphi\le\frac\pi2$. So $\theta'\ge\frac\pi\delta\theta(1-\theta)\ge b_iD_i\theta(1-\theta)$. For $\varphi=0$ and $\varphi=\frac\pi2$ the right side is $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:several}]
Suppose that such a model exists. By Theorem~\ref{thm:main}(b) its loss odds $w$ satisfy $w(0)=0$, $w_o(T)=c$ and $w'-\Psi(u,w)\ge0$. On $[x_j,x_{j+1}]$ we compare $w$ with $\Phi_{\cdot,x_j}(v_j)$, which has the same value at $x_j$. If $w'-\Psi(u,w)=0$ on this interval, then $v_{j+1}=\Phi_{x_{j+1},x_j}(v_j)$. Otherwise $v_{j+1}$ is larger in every coordinate, by Lemma~\ref{lem:comp}. This is~(i). In the same way $w(T)\ge\Phi_{T,x_k}(v_k)$, which gives~(ii).

Conversely, suppose that (i) and~(ii) hold. On $[x_j,x_{j+1}]$ let $w=\Phi_{\cdot,x_j}(v_j)$ if $v_{j+1}=\Phi_{x_{j+1},x_j}(v_j)$, and otherwise let $w$ be the function from Lemma~\ref{lem:bridge} with $w(x_j)=v_j$ and $w(x_{j+1})=v_{j+1}$. On $[x_k,T]$ let $y=\Phi_{T,x_k}(v_k)$. If $y_o=c$, let $w=\Phi_{\cdot,x_k}(v_k)$. If $y_o<c$, we take the function from Lemma~\ref{lem:bridge} with $w(x_k)=v_k$ and $w(T)=y+(c-y_o)\mathbf 1$. At the ends of each interval $w'=\Psi(u,w)$. So the one-sided derivatives at $x_j$ are both equal to $\Psi(x_j,v_j)$, and $w$ is continuously differentiable on $[0,T]$. It satisfies all conditions of Theorem~\ref{thm:main}(b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:prop}]
Let $m_{ji}$ be the expected number of surviving lineages in state $i$ at age $x_j$, and let $r_j$ be the vector with the coordinates $\pi_{ji}/m_{ji}$. By Corollary~\ref{cor:count} we need a model with the loss odds $\eps_jr_j$ at age $x_j$ for all $j$. We use Theorem~\ref{thm:several} and choose the $\eps_j$ in the order $\eps_k,\dots,\eps_1$. By Lemma~\ref{lem:flow}(b), $\Phi_{u,s}(\eps r_j)\to\Phi_{u,s}(0)=0$ as $\eps\to0$. Since $c>0$, all small enough $\eps_k>0$ satisfy~(ii). If $\eps_{j+1}$ is chosen, then for all small enough $\eps_j>0$ the vector $\eps_{j+1}r_{j+1}$ is larger than $\Phi_{x_{j+1},x_j}(\eps_jr_j)$ in every state. For $j=0$ condition~(i) says that $\eps_1r_1$ is positive. For the lost lineages in families with living members we replace $m_{ji}$ by $m_{ji}-h_{ji}$, where $h_{ji}$ is the number $h_i$ at age~$x_j$.
\end{proof}

\subsection*{One age}
\begin{proof}[Proof of Theorem~\ref{thm:cap}{\rm(a)}]
By Lemma~\ref{lem:flow}, $g(L\mathbf 1)$ is nondecreasing in $L$, positive for $L>0$ and at most $1/(e^{\underline b(T-x)}-1)$. So $H$ exists and $0<H<\infty$. Every $v\in[0,\infty)^S$ satisfies $v\le L\mathbf 1$ for large $L$, so
\begin{equation}\label{eq:gH}
g(v)\le H\qquad\text{for all }v\in[0,\infty)^S .
\end{equation}
Fix a state $j$, and let $z^L=\Phi_{\cdot,x}(Le_j)$. We first show the following for every state $i$.

\emph{Claim. For all $\alpha>0$ and $\eta\in(0,T-x)$ there is $L_0$ such that for every $L\ge L_0$ there is an age $r\in[x,x+\eta]$ with $z^L_i(r)\ge\alpha$.}

For $i=j$ we take $L_0=\alpha$ and $r=x$. By~(M3) it remains to prove the claim for $i$ if it holds for a state $k$ such that $a_{ik}$ is positive on $[0,T]$. Let $a_0>0$ be the minimum of $a_{ik}$ on $[0,T]$. Let $\alpha'>0$, and let $L_0$ be the number from the claim for $k$, with $\alpha'$ in place of $\alpha$. Suppose that $L\ge L_0$, but $z=z^L$ satisfies $z_i<\alpha$ on all of $[x,x+\eta]$. There is $r\in[x,x+\eta]$ with $z_k(r)\ge\alpha'$. On $[r,x+\eta]$ we have $z_k>0$ and
\[
z_i'\ge a_0z_k-Kz_i(1+z_i)\ge a_0z_k-K\alpha(1+\alpha),\qquad(\log z_k)'\ge-K(1+z_k).
\]
In the derivative of $z_i+\frac{a_0}K\log z_k$ the terms with $z_k$ cancel, and it is at least $-a_0-K\alpha(1+\alpha)$. We integrate from $r$ to $x+\eta$ and use that $z_i(r)\ge0$, that $z_k(r)\ge\alpha'$, and that $z_k(x+\eta)\le1/(e^{\underline b\eta}-1)$ by Lemma~\ref{lem:flow}(a). This gives
\[
z_i(x+\eta)\ \ge\ \frac{a_0}K\Bigl(\log\alpha'+\log(e^{\underline b\eta}-1)\Bigr)-\eta\bigl(a_0+K\alpha(1+\alpha)\bigr).
\]
If $\alpha'$ is large enough, then the right side is at least $\alpha$, a contradiction. So with such an $\alpha'$ the number $L_0$ has the required property for $i$. This proves the claim.

Now let $M_0>0$ and $\kappa=\log(1+1/M_0)$. We choose $\eta\in(0,T-x)$ with $K\eta\le\frac\kappa2$ and $\alpha$ with $\log(1+1/\alpha)\le\frac\kappa2$. By the claim and Lemma~\ref{lem:flow}(c), for all large $L$ and all $i$ we have $\log(1+1/z^L_i(x+\eta))\le\kappa$, that is, $z^L_i(x+\eta)\ge M_0$. By Lemma~\ref{lem:flow}(a), $\Phi_{x+\eta,x}(M_0\mathbf 1)\le M_0\mathbf 1$. We carry both sides over from $x+\eta$ to $T$ and get $g(Le_j)\ge g(M_0\mathbf 1)$ for all large $L$. With~\eqref{eq:gH} it follows that $g(Le_j)\to H$.
\end{proof}

For constant rates and equal $b_i$, the solutions of~\eqref{eq:flow} give the Laplace transforms of a multitype Feller diffusion~\cite[Eqs.~(5)--(6)]{CR08}. In these terms, (a) says that at a fixed time almost surely either all types are present or none is. For a class of interacting diffusions with irreducible migration, the proof of~\cite[Lemma~8.2]{HW07} shows that at a fixed time almost surely all components are positive if one of them is.

\begin{proof}[Proof of Theorem~\ref{thm:cap}{\rm(b)}]
Note that $p\le1/(1+H)$ means $c\ge H$. By Corollary~\ref{cor:count}, we have to decide whether all vectors $v$ with positive coordinates $v_i=n_i/m_i$ are possible at age~$x$. If $c\ge H$, then they are, by~\eqref{eq:oneage} and~\eqref{eq:gH}. Conversely, if all vectors $L\mathbf 1$ with $L>0$ are possible, then $g(L\mathbf 1)\le c$ for all $L$, so $H\le c$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cap}{\rm(c)}]
Now $0<c<H$. By Lemma~\ref{lem:flow}(b), $g(re_i)$ is continuous and strictly increasing in $r\ge0$. It is $0$ for $r=0$ and tends to $H>c$ by~(a). So there is exactly one $R_i>0$ with $g(R_ie_i)=c$.

\emph{Concavity.} Let $\theta_i\ge0$ with $\sum_i\theta_i=1$, and let $v=\sum_i\theta_iR_ie_i$. We show that
\begin{equation}\label{eq:face}
g(v)\ge c,\qquad\text{and}\quad g(v)>c\ \text{ if there are at least two states and all $\theta_i>0$.}
\end{equation}
The first part is an instance of a theorem of Keller-Ressel, Mayerhofer and Smirnov~\cite[Theorem~1]{KMS10}: if the right side of a differential equation is convex and quasi-monotone increasing, then its solutions are convex functions of the starting value. Applied to $-\Psi(u,-z)$, it says that $g$ is concave. Since we also need the second part, we give the short proof. Let $z^{(i)}=\Phi_{\cdot,x}(R_ie_i)$ and $y=\sum_i\theta_iz^{(i)}$. Then $y(x)=v$, and since $A$ is linear,
\[
y_l'-\Psi_l(u,y)=-b_l\Bigl(\sum_i\theta_i\bigl(z^{(i)}_l\bigr)^2-y_l^2\Bigr)\le0
\]
for all $l$, by the Cauchy--Schwarz inequality. So $\Phi_{\cdot,x}(v)\ge y$ by Lemma~\ref{lem:comp}, and $g(v)\ge\sum_i\theta_ig(R_ie_i)=c$. At $u=x$ the expression in the large brackets is $\theta_lR_l^2-\theta_l^2R_l^2$. This is positive if $0<\theta_l<1$, and then Lemma~\ref{lem:comp} gives the strict inequality.

\emph{Upper bound.} Let $C=\max_im_iR_i$. Consider a model with the same survivors' law as $M$ and the loss odds $v$ at age $x$. By Corollary~\ref{cor:count} the expected total number of lost lineages at age $x$ is $\sum_im_iv_i$. If $v=0$, then this is $0<C$. Otherwise all $v_i>0$ and $g(v)\le c$, by~\eqref{eq:oneage}. Let $\sigma=\sum_iv_i/R_i$. Suppose that $\sigma>1$. By~\eqref{eq:face} with $\theta_i=v_i/(\sigma R_i)$ we have $g(v/\sigma)\ge c$. Since $v\ge v/\sigma$ and $v\ne v/\sigma$, Lemma~\ref{lem:flow}(b) gives $g(v)>g(v/\sigma)\ge c$, a contradiction. So $\sigma\le1$ and
\[
\sum_im_iv_i=\sum_i(m_iR_i)\,\frac{v_i}{R_i}\le C\sigma\le C .
\]
If there are at least two states, then $\sigma=1$ is impossible as well, by the second part of~\eqref{eq:face}. So in this case the total is always less than~$C$.

\emph{Sharpness.} Let $i$ be a state with $m_iR_i=C$, let $0<\eta<1$ and $v'=(1-\eta)R_ie_i$. Then $\eps=c-g(v')>0$. The coordinates of $v=v'+\eps\mathbf 1$ are positive, and $g(v)\le g(v')+\eps=c$ by Lemma~\ref{lem:flow}(b). So $v$ is possible by~\eqref{eq:oneage}, and $\sum_lm_lv_l\ge(1-\eta)C$. Since $\eta$ is arbitrary, $C$ is the least upper bound. If there is only one state, then $v=R_ie_i$ is possible and gives the total~$C$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:special}]
(a) Let $L>0$ and $y(u)=1/\bigl((1+\frac1L)\exp(\int_x^ub\,dr)-1\bigr)$ for $u\in[x,T]$. Then $y(x)=L$, $y'=-by(1+y)$ and $A(y\mathbf 1)=0$. So $\Phi_{u,x}(L\mathbf 1)=y(u)\mathbf 1$ and
\begin{equation}\label{eq:gL}
g(L\mathbf 1)=\frac1{(1+\frac1L)e^B-1}\to\frac1{e^B-1}\qquad(L\to\infty).
\end{equation}
Hence $1/(1+H)=1-e^{-B}$, and Theorem~\ref{thm:cap}(b) gives the second statement.

(b) By Theorem~\ref{thm:cap}(c) the maximum is $mR$ with $g(R)=c$, and it is attained. Here $m=pe^B$, because $-m'=bm$ and $m(T)=p$ by the proof of Corollary~\ref{cor:count}(b). By~\eqref{eq:gL}, $g(R)=c$ means $(1+\frac1R)e^B=1+\frac1c=\frac1{1-p}$, that is, $R=(1-p)e^B/\bigl(1-(1-p)e^B\bigr)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:given}]
Consider any model $\tilde M$ with the same seen rates as $M$. By Lemma~\ref{lem:F} and induction over the tree, $\tilde F^t=F^t$ for all $t$, so $\tilde D^t_o(T)/\tilde p=F^t_o(T)=D^t_o(T)/p$. By the proof of Corollary~\ref{cor:count}(b), the numbers $m_i/p$ solve a linear equation that depends only on $b$ and $a$, with the value $1$ for $i=o$ and $0$ for $i\ne o$ at age $T$, and $\sum_i(h_i/p)U_{ik}(x)=F^t_o(T)$ for the tip $t$ with state~$k$. So $m_i/p$ and $h_i/p$ are the same for $\tilde M$ and $M$. By Corollary~\ref{cor:count}(a), given that the founder is surviving, the expected number of lost lineages in state $i$ at age $x$ is $(m_i-h_i)\tilde w_i(x)/p$ in the model~$\tilde M$.

So we need a model with the seen rates $b,a$ and the loss odds $v_i=n_ip/(m_i-h_i)>0$ at age $x$. Let $w$ be the function from Lemma~\ref{lem:bridge} on $[0,x]$ with $w(0)=0$ and $w(x)=v$, and let $w=\Phi_{\cdot,x}(v)$ on $[x,T]$. As in the proof of Theorem~\ref{thm:several}, $w$ is continuously differentiable and satisfies~\eqref{eq:ineq}. Lemma~\ref{lem:inverse}(ii) gives the model.
\end{proof}

\section{Protected products and reversals}

\begin{proof}[Proof of Proposition~\ref{prop:protected}]
By Theorem~\ref{thm:main}(a) both models have the same $a$ and $b$, and by~\eqref{eq:seen} $q_{ij}=a_{ij}s_i/s_j$. Along a closed route the factors $s_i/s_j$ cancel, so both products are equal to the product of the $a_{i_{k-1}i_k}$. In~(b) we have $b_i/b_j=s_i/s_j$, so $q_{ij}=a_{ij}b_i/b_j$, and the same holds for $\tilde q$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
We have $(Aw)_0=2(d-3)x$ and $(Aw)_1=(3-d)x$. So the numerators of the death rates in~\eqref{eq:inverse} are
\begin{align*}
3-2(d-3)x+3x(1+3x)&=3+(9-2d)x+9x^2,\\
d-(3-d)x+dx(1+dx)&=d+(2d-3)x+d^2x^2 .
\end{align*}
For $d=1$ they are $3+7x+9x^2$ and $1-x+x^2$, and for $d=6$ they are $3-3x+9x^2$ and $6+9x+36x^2$. All of them are positive for $x\ge0$. So~\eqref{eq:ineq} holds, and Lemma~\ref{lem:inverse}(ii) gives two models with the same seen rates and $p=1/(1+w_0(3))=\frac1{10}$. By Theorem~\ref{thm:main}(a) they have the same survivors' law. For $d=1$ we have $q_{01}<q_{10}$ if and only if $\sqrt2\,(1+x)<1+3x$, which is true for $x\ge\frac12$. For $d=6$ we have $q_{01}\ge2>1\ge q_{10}$ at all ages.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Let $r_i=1+w_i$ and $z=\log(r_0/r_1)$, so that $z(0)=0$. Suppose that $b_0=b_1=\beta$ on $[0,x]$, where $\beta$ may depend on the age. We divide~\eqref{eq:w} by $r_i$ and subtract. On $[0,x]$ this gives
\begin{equation}\label{eq:z}
z'=\mu_0-\mu_1-\beta(r_0-r_1)-a_{01}(1-e^{-z})-a_{10}(e^z-1).
\end{equation}

(a) By~(M3), $a_{10}$ and $q_{10}$ are positive. By~\eqref{eq:ratio}, $q_{01}/q_{10}=(a_{01}/a_{10})e^{-2z}$. So the assumptions at age $x$ give $z(x)\ge\frac12\log(a_{01}(x)/a_{10}(x))>0$. Let $y$ be the last zero of $z$ in $[0,x]$. On $(y,x]$ we have $z>0$, hence $r_0>r_1$, and~\eqref{eq:z} gives $z'<\mu_0-\mu_1$. Therefore
\[
z(x)=\int_y^xz'\,du<\int_y^x(\mu_0-\mu_1)\,du\le\int_0^x(\mu_0-\mu_1)^+\,du .
\]

(b) Let $\kappa=\sqrt{g/l}>1$. For an integer $n\ge2$ let $\tau(u)=(u/x)^n$, $w_1=\tau$ and $w_0=(2\kappa-1)\tau$ on $[0,T]$. We check~\eqref{eq:ineq}. For $i=0$ the right side is at most $g(w_1-w_0)\le0\le w_0'$. For $i=1$ it is at most $l(w_0-w_1)=2l(\kappa-1)\tau$, and $w_1'(u)=\frac nu\tau(u)$ for $u>0$ is at least as large if $n\ge2lT(\kappa-1)$. At $u=0$ both sides are $0$, because $n\ge2$. So for large $n$, Lemma~\ref{lem:inverse}(ii) gives a model with the required seen rates. At age $x$ we have $r_0/r_1=2\kappa/2=\kappa$, and by~\eqref{eq:ratio} $q_{01}/q_{10}=(g/l)\kappa^{-2}=1$.

The quotient $r_0/r_1=(1+(2\kappa-1)\tau)/(1+\tau)$ is increasing in $\tau$, so $z\ge0$ and $z'\ge0$. By~\eqref{eq:z}, $\mu_0-\mu_1\ge0$ on $[0,x]$, and
\[
\int_0^x(\mu_0-\mu_1)^+\,du=z(x)+\int_0^x\bigl(\beta(r_0-r_1)+g(1-e^{-z})+l(e^z-1)\bigr)du .
\]
Here $z(x)=\log\kappa=\frac12\log\frac gl$. Moreover $r_0-r_1=2(\kappa-1)\tau$, and both $1-e^{-z}=(r_0-r_1)/r_0$ and $e^z-1=(r_0-r_1)/r_1$ are at most $r_0-r_1$. So the last integral is at most $2(\kappa-1)(\beta+g+l)\int_0^x\tau\,du=2(\kappa-1)(\beta+g+l)x/(n+1)$, which is less than $\eps$ if $n$ is large.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorems~\ref{thm:main}, \ref{thm:several}, \ref{thm:cap} and~\ref{thm:threshold} and Propositions~\ref{prop:protected} and~\ref{prop:pair} have been proved formally in Lean~4 (version 4.35.0) with Mathlib, together with parts of the other results on lost lineages. There are two files, \texttt{LostLineages.lean} with eleven theorems and \texttt{LostTotals.lean} with nine. The second one imports the first one, and the namespaces have the same names as the files. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. We refer to commit \texttt{285da7db5c2b32c5b401a07a19e3197acfe75ce5}, where the only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

In the first file, the theorems \texttt{extinction\_exists} and \texttt{likelihood\_exists} say that~\eqref{eq:E} has a unique solution, with $0\le E_i<1$, and that~\eqref{eq:D} has a unique solution for every dated tree of age less than~$T$. Theorem~\ref{thm:main}(a), (b) and the uniqueness in~(c) are \texttt{same\_law\_iff}, \texttt{all\_histories} and \texttt{history\_unique}. The statement about $k=1$ in Corollary~\ref{cor:prop} is \texttt{any\_composition}. Proposition~\ref{prop:protected} is \texttt{cycle\_products} and \texttt{equal\_splitting}, and Proposition~\ref{prop:pair} is \texttt{reversal\_example}. Theorem~\ref{thm:threshold} is \texttt{hazard\_threshold} and \texttt{hazard\_sharp}.

In the second file, \texttt{carry\_spec} says that~\eqref{eq:flow} has a unique solution for $v\ge0$, and that it is nonnegative. Theorem~\ref{thm:several} is \texttt{several\_ages}, and \eqref{eq:oneage} is \texttt{one\_age}. Corollary~\ref{cor:prop} is \texttt{any\_proportions}. Theorem~\ref{thm:cap}(a), (b) and~(c) are \texttt{cutoff\_spec}, \texttt{any\_number} and \texttt{sharp\_cap}. Corollary~\ref{cor:special}(a) is \texttt{equal\_splitting\_rule}, and Proposition~\ref{prop:given} is \texttt{unknown\_survival}.

The formal statements differ from the text as follows. No random process is constructed in Lean. There, $E$ and $D^t$ are by definition solutions of~\eqref{eq:E} and~\eqref{eq:D}, and the survivors' law is defined through them. It is not formalized that they are the probabilities and densities of the branching process, or that the loss odds are quotients of expected numbers. The formal version of Theorem~\ref{thm:main}(c) says that two models with the same survivors' law and the same loss odds have the same rates, without the formulas~\eqref{eq:inverse}. That of Proposition~\ref{prop:protected}(a) does not mention the product of the seen rates. That of Proposition~\ref{prop:pair} says that two models with the same survivors' law, $p=\frac1{10}$ and the stated directions exist. It gives their switching rates at age~$1$, but no other rates.

In the second file, and in \texttt{any\_composition}, all statements are about loss odds and not about expected numbers of lineages. So \texttt{any\_proportions} prescribes the proportions of the loss odds at each age, \texttt{any\_number} is about all positive vectors of loss odds, and \texttt{sharp\_cap} is about the sums $\sum_i\omega_iw_i(x)$ for all weights $\omega_i>0$. The number $H$ is defined there as the supremum of $g(n\mathbf 1)$ over the natural numbers $n$, and \texttt{cutoff\_spec} contains the two limits in Theorem~\ref{thm:cap}(a), for equal coordinates and for a single one. The statement \texttt{equal\_splitting\_rule} gives the condition on~$p$ in Corollary~\ref{cor:special}(a), but not the formula for~$H$. The statement \texttt{unknown\_survival} says that all positive loss odds at age $x$ are possible if only the law given survival is known. The expected numbers given survival in Proposition~\ref{prop:given}, Corollary~\ref{cor:count}, Corollary~\ref{cor:special}(b), the example with two states after it, and the comments in the text have not been formalized.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) was asked for the big gaps in the study of genome evolution. It posed the question how different the genomes of extinct lineages were, and whether the laws of genome evolution would look the same if they had been counted.
\item In separate sessions, GPT-6.3 Astra (OpenAI) and Claude Opus 5.6 worked on this question. GPT-6.3 Astra found Theorem~\ref{thm:main}, the statement that any proportions are possible at one age with small totals (now a part of Corollary~\ref{cor:prop}), the counts in Corollary~\ref{cor:count}, Proposition~\ref{prop:protected}(b), the two models in Proposition~\ref{prop:pair} and Theorem~\ref{thm:threshold}. Claude Opus 5.6 found the formulas~\eqref{eq:inverse} separately, with other examples of models that cannot be distinguished if the founder is surviving. Both found Proposition~\ref{prop:protected}(a). Then each model checked the results of the other.
\item Claude Opus 5.6 wrote the formal statement of these results, a detailed proof for it, and the Lean proof, in separate sessions. Both models compared the formal statement with the claims.
\item Theorem~\ref{thm:several}, Theorem~\ref{thm:cap} and their proofs were found by GPT-6.3 Astra (OpenAI) in a conversation in ChatGPT, in which the author had asked it for an opinion on a description of the project that led to version~1 of this paper. Claude Opus 5.6 and GPT-6.3 Astra checked them in separate sessions, and Claude Opus 5.6 tested the formulas numerically, simplified the proofs, and wrote the formal statements, a detailed proof for them and the Lean proof.
\item Both models searched for earlier work.
\item Claude Opus 5.6 wrote the text of this paper, and GPT-6.3 Astra checked the drafts.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorems~\ref{thm:main}, \ref{thm:several} and~\ref{thm:cap} for two or more states, or of Theorem~\ref{thm:threshold}, in searches through December 30, 2026, but those searches were not exhaustive. The parts that were known, and the source of the cancellation in Proposition~\ref{prop:protected}, are named where they stand. Version~1 of this paper had, instead of Theorems~\ref{thm:several} and~\ref{thm:cap}, only the statement that at any one age all positive proportions are possible if the total is small enough. We know~\cite{Cha96} only from lecture notes that present its argument. We would be glad to hear of any work that we missed.

\end{document}